\documentclass[11pt,letterpaper,leqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype,booktabs,graphicx}
\usepackage[hmargin=0.97in,vmargin=0.72in]{geometry}
\usepackage{xcolor}
\definecolor{inkblue}{RGB}{27,46,135}
\usepackage[colorlinks=true,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue]{hyperref}
\hypersetup{pdfstartview=FitH,pdfproducer={},pdfcreator={},pdftitle={},pdfauthor={},pdfsubject={},pdfkeywords={}}
\pdftrailerid{}
\newtheorem{theorem}{Theorem}

\newcommand{\E}{\mathbb E}

\allowdisplaybreaks[2]
\newtheorem{proposition}{Proposition}
\newtheorem{shellcor}{Corollary}
\theoremstyle{remark}
\newtheorem*{spectrum}{Spectral assumption}
\newtheorem*{remark}{Remark}
\DeclareRobustCommand{\NoUppercaseSubtitle}{Sharp Thresholds Across Many Energy Shells}
\title[One Frozen State and Many Energy Shells]{One Frozen State Can Defeat\\
 von Neumann's Quantum Ergodic Theorem\\[5pt]
 \normalfont\normalsize\itshape\NoUppercaseSubtitle}

\author{C.\,M. Hong}
\address{Orchestration AI, Inc.}
\date{30 December 2026}
\thanks{DOI: \href{https://doi.org/10.5281/zenodo.25796407}{10.5281/zenodo.25796407}}
\newcommand{\PP}{\mathbb P}
\newcommand{\KL}{\operatorname{KL}}
\newcommand{\X}{\mathcal X}

\newcommand{\C}{\mathbb C}
\newcommand{\eps}{\varepsilon}
\newcommand{\conv}{\xrightarrow{\ \PP\ }}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\av}[1]{\overline{#1}}

\newcommand{\Sh}{S_{\rm Sh}}

\edef\archivefile{\detokenize{One Frozen State Can Defeat von Neumann's Quantum Ergodic Theorem.zip}}
\IfFileExists{\archivefile}{%
  \immediate\pdfobj stream attr {/Type /EmbeddedFile /Params << /Size \pdffilesize{\archivefile} >>} file {\archivefile}%
  \edef\efstream{\the\pdflastobj}%
  \immediate\pdfobj{<< /Type /Filespec /F (\archivefile) /EF << /F \efstream\space 0 R >> >>}%
  \edef\effile{\the\pdflastobj}%
  \pdfnames{ /EmbeddedFiles << /Names [(\archivefile) \effile\space 0 R] >> }}{}
\begin{document}
\begin{abstract}
One quantum state, frozen in time, can defeat von Neumann's quantum ergodic theorem once the theorem must cover many energy shells. His 1929 result says that, for most macroscopic measurements, every initial state in a given shell spends almost all its time near equilibrium. Randomize the measurement independently in $D4^D$ shells of dimension $D=m^3$. With probability tending to one, some stationary state keeps at least three quarters of its weight in one of $m$ equal cells forever, where equilibrium allots $1/m$. Every shell still meets von Neumann's size condition.\par
The guarantee fails at three sharp thresholds. The logarithm of the shell count must reach order $D/\sqrt m$ for normalized observables, $D/\log m$ for entropy and $D$ for a fixed binary observable. Below the first scale, the guarantee covers every state in every shell. With the same rank profile, if shell dimensions grow at least as fast as a fixed positive power of the shell index, the guarantee holds almost surely in all but finitely many shells at each fixed tolerance.\par
Within one shell, both time-averaged errors vanish exactly when the average cell dimension diverges. We also prove that a random pure state loses at least a fraction $\omega$ of its maximal coherence with exact exponent $-\log(1-\omega)$, settling a question left open by Wakakuwa in 2024.
\end{abstract}
\maketitle

\section{Which states does a typical setting cover?}
Von Neumann's calculation fixes one shell, and there his theorem stands. We ask what happens when the guarantee must cover many shells at once.

An energy shell groups nearby energy levels. A macroscopic measurement divides the shell into mutually orthogonal subspaces called cells. We call an energy eigenstate frozen because its cell probabilities never change. Time evolution multiplies the state vector by a phase, which disappears on squaring the projection norms.

Choose one candidate eigenstate per shell before drawing the measurements. After the draw, inspect the candidates and select the worst one. For the example in Theorem~\ref{counter}, $L=D4^D$ independent shells suffice. The exponential rate matters. Theorem~\ref{many} gives the limits for different rates of growth of $L$. The failure in the title concerns this simultaneous guarantee.

The example needs many shells of modest dimension relative to their number. For the same rank profile $D_a=m_a^3$, suppose instead that shell $a$ has dimension at least $a^\delta$ for some fixed $\delta>0$ and all large $a$. Corollary~\ref{unequal} then gives an almost sure guarantee for every state in all but finitely many shells at each fixed tolerance, even when the measurements are dependent.

\begin{spectrum}
In each complex shell of dimension $D$, the energy levels $E_i$ are simple. If $i\ne j$ and $E_i-E_j=E_k-E_l$, then $(i,j)=(k,l)$. We impose no restriction on gaps between different shells.
\end{spectrum}
Write $e_i$ for the energy eigenvectors. Rotate one decomposition of positive ranks $d_\nu$, $\sum_\nu d_\nu=D$, by a Haar unitary, obtaining projections $P_1,\ldots,P_m$. Set

\[
 q_\nu=d_\nu/D,\qquad p_\nu(t)=\norm{P_\nu\psi_t}^2,\qquad
 \psi_t=\sum_i c_i e^{-\mathrm i E_i t}e_i,\qquad \sum_i|c_i|^2=1.
\]
\newpage
For a single vector $v$ write $p(v)=(\norm{P_\nu v}^2)_\nu$. Define
\[
 \X(p)=\sum_\nu (p_\nu-q_\nu)^2/q_\nu,\qquad
 \KL(p\Vert q)=\sum_\nu p_\nu\log(p_\nu/q_\nu)
\]
with $0\log0=0$ and natural logarithms. Put $w_i=|c_i|^2$. A bar denotes $\lim_{T\to\infty}T^{-1}\int_0^T$. Our two errors are
\begin{equation}\label{metrics}
 R^2=\sup_{\psi,\eta\ne0}
 \frac{\av{[\eta\cdot(p(t)-q)]^2}}{\sum_\nu q_\nu\eta_\nu^2},
 \qquad H=\sup_\psi\av{\KL(p(t)\Vert q)} .
\end{equation}
The real values $\eta_\nu$ are constant in time and may depend on the setting. The mean in $H$ is the entropy deficit in nats. Each integrand is continuous in the phases on the torus $\mathbb T^D$, including at zero cell mass. Trigonometric polynomials approximate it uniformly \cite{fourier}. For a character, time averaging keeps only zero frequency. By Stone--Weierstrass, finite sums of characters with continuous coefficients in the state and setting also approximate uniformly on the product of these compact spaces. Hence the means are continuous in the parameters and the suprema measurable, taking $\eta$ on the compact unit ellipsoid.

\begin{theorem}[One shell]\label{one}
For every sequence of positive rank profiles as $D\to\infty$,
\[
 \sup_\psi\left|\av{\X(p(t))}-m/D\right|\conv0,\qquad
 R^2-m/D\conv0,\qquad H\conv0\ \Longleftrightarrow\ m/D\to0.
\]
\end{theorem}
The error term here is additive. A few one-dimensional cells are allowed. Uniform relative accuracy in each individual cell would be a different requirement.

For even $m$ and equal ranks, let $P_{\rm h}=\sum_{\nu\le m/2}P_\nu$ and $Z(p)=\sum_{\nu\le m/2}p_\nu$. The binary observable is fixed by its labels before sampling. Its error is
\[
 B=\sup_\psi\sqrt{\av{(Z(p(t))-1/2)^2}} .
\]
Write $R_*,H_*,B_*$ for the respective maxima over $L$ shells. We use independent Haar rotations for these maxima unless explicitly stated otherwise.

\begin{theorem}[Simultaneous failure]\label{counter}
Let $m$ tend to infinity through even integers, $D=m^3$, $d_\nu=m^2$ and $L=D4^D$. With probability at least $1-e^{-4D}$, one of $L$ preassigned energy eigenstates has first-cell error and entropy deficit at least
\[
 3/4-1/m\qquad\text{and}\qquad (3/4)\log m-\log 2
\]
respectively at every time. In every shell the size parameter in \cite[p.~58]{vn} is $(\log(D/m))\sum_\nu 1/d_\nu=2\log(m)/m\to0$.
\end{theorem}

\begin{theorem}[Sharp thresholds]\label{many}
Let $D=md$ with common cell rank $d=d(m)\ge1$, $m\to\infty$, and let $L=L(m)\ge1$ be an integer. Use independent rotations, with the same ranks in every shell. In each row assume the indicated rank condition and $\log L/v\to c$ for a fixed $0\le c<\infty$. The last column gives the limit in probability.
\[
\begin{array}{@{}l@{\quad}l@{\qquad}l@{\quad}l@{}}
\toprule
 \text{Statistic} &\text{Speed }v &\text{Sufficient rank condition}&\text{Limit}\\
\midrule
 R_* & D/\sqrt{m} & d/(\sqrt m\log m)\to\infty & c\\[2pt]
 H_* & D/\log m & d/((\log m)^3\log\log m)\to\infty & c\\[2pt]
 B_* & D & d\ge1,\ m\text{ even} & \tfrac12\sqrt{1-e^{-2c}}\\[2pt]
 H_*/\log m & D & d\ge1 & 1-e^{-c}\\
\bottomrule
\end{array}
\]
The binary row also holds for a Haar projector of rank $D/2$ along any sequence of even $D\to\infty$.
\end{theorem}
The first rank condition suffices for all four rows when $m$ is even. In particular $d=m^2$ gives the example in the abstract. The growth scales for $L$ are sharp under the stated hypotheses. We make no necessity claim for the first two rank conditions.

For $\log L\sim D/\log m$ in the example, the worst entropy deficit tends to one nat and the binary error tends to zero. At $\log L\sim cD$ a positive fraction of $\log m$ can be lost. The two entropy rows answer different questions.

\section{Which shell is fixed in the 1929 argument?}
Page references are to the original \cite{vn}. Parenthesized numbers prefixed by T refer to Tumulka's translation \cite{trans}, which numbers previously unnumbered displays. On p.~47 von Neumann allows \emph{mehrere (oder alle)} shell weights to be nonzero. With $u_a$ the squared norm in shell $a$ and $\Delta_a$ its projection, his reference state is $\sum_a u_a\Delta_a/D_a$ (T33). Pages 49 and 51 give the two entropy expressions and the mean square of the observable used for normalization. Pages 53 and 57 take a maximum that may be restricted to occupied shells (T84, T108--109). Page 58 and its footnote emphasize validity \emph{für alle $\psi$ und $A$} (T111 and footnote 37). On p.~54 he fixes the shell when changing basis. The parenthesis \emph{$a$ fest!} on p.~61 makes that restriction explicit.

We take a prescribed shell as the setting of von Neumann's probability calculation. He gives no joint law on a growing family of shells and notes on p.~58 that a state usually occupies just one shell. Our frozen state also occupies only one shell. What changes is when we select that shell. Product Haar measure gives invariance under separate changes of frame in each shell. If all shells use the same random frame in matched coordinates, with the same ranks and spectra up to an energy shift, their errors coincide.

More precisely, let $G_a$ be success for every state in shell $a$ at a prescribed tolerance. Small $\sup_a\PP(G_a^c)$ need not make $\PP(\bigcup_aG_a^c)$ small. A sufficient condition for simultaneous success in a sequence of families is $\sum_a\PP(G_a^c)=o(1)$, valid with any dependence. For a fixed finite number of shells this follows from marginal convergence. An independent countable family can even have growing dimensions and infinitely many bad shells almost surely. Use a finite block as in Theorem~\ref{counter} for each even $m$. The probabilities of missing a whole block are summable.

For a finite family, the global suprema over all states, including superpositions of shells, equal the maxima used above. Omit zero-weight shells and normalize the vector in each remaining shell. Subtracting the entropy formulas on p.~49 cancels the terms involving $\log u_a$ and gives $\sum_a u_a\KL(p_a\Vert q_a)$. The squared observable error is at most $\sum_a u_a[\eta_a\cdot(p_a-q_a)]^2$ pointwise by convexity. The global denominator is $\sum_a u_a\sum_\nu q_{\nu,a}\eta_{\nu,a}^2$. Averaging gives the upper bound, and support on one shell gives equality. The same argument works for the binary projector. No gap condition across distinct shells is needed.

\begin{remark}[The equality on page 53]
With $a_{ij}=\langle e_i,P e_j\rangle$, $q=\operatorname{rank}(P)/D$, put $M=\max_{i\ne j}|a_{ij}|^2$ and $N=\max_i(a_{ii}-q)^2$. The equality in T81 and the corresponding German display should read
\[
 \av{(\norm{P\psi_t}^2-q)^2}\ \le\
 \sum_{i\ne j}w_iw_jM+\left(\sum_i w_i\sqrt N\right)^2
 \ \le\ M+N.
\]
The first inequality follows by bounding each off-diagonal term by its maximum in the time average and using the triangle inequality on the diagonal sum. For energies $0,1,3$, project onto $(\sqrt{1/3},\sqrt{2/3},0)$. In state $e_1$ the left side is zero and the middle expression is $1/9$. The subsequent bound T82 stands. The distinction has no effect on the results below.
\end{remark}

\subsection*{The size question}
Page 55 estimates the order from mean entries before warning about maxima. Pages 56--57 ask whether the extra restriction reflects the proof method. We read $\bar s_a\gg1$ on p.~57 as divergence of the arithmetic mean rank. The arXiv translation at the end of \S2.5 prints the opposite sign, inconsistent with its own preceding discussion. Theorem~\ref{one} addresses precisely the two averaged quantities in \eqref{metrics}.

\section{One frozen state among many shells}
\begin{proof}[Proof of Theorem~\ref{counter}]
Choose each designated eigenvector before sampling. The squared moduli of its coordinates in a Haar basis have the law of independent mean-one exponentials divided by their sum. Indeed independent standard complex Gaussian entries have uniform direction by unitary invariance and exponential squared moduli. Changing variables to total and proportions has Jacobian $G^{D-1}$ for total $G$, giving uniform measure on the simplex. Equivalently these are the $D$ spacings of $D-1$ independent uniform cuts of $[0,1]$, by the constant density of the order statistics. In particular the first coordinate mass $X$ satisfies
\begin{equation}\label{cap}
 \PP(X\ge x)=(1-x)^{D-1},\qquad 0\le x\le1 .
\end{equation}
The first cell contains this coordinate. The probability that no designated first coordinate reaches $3/4$ is $(1-4^{1-D})^{D4^D}\le e^{-4D}$. A successful shell has $p_1\ge3/4$. Grouping all other cells together yields
\begin{equation}\label{binary}
 \KL(p\Vert q)\ge p_1\log m-h(p_1)\ge p_1\log m-\log 2,
\end{equation}
where $h(t)=-t\log t-(1-t)\log(1-t)$. The projector onto the first cell of every shell is one rule, fixed by its labels. Both errors are constant for the selected eigenstate. To realize suitable spectra, translate and rescale $2^1,\ldots,2^D$ into disjoint shell intervals. The power of two dividing each positive difference determines the smaller index, then the larger one is determined.
\end{proof}

For $m=10$, this construction uses $D=1000$ and roughly $1.15\times10^{605}$ shells. If $D$ itself grows exponentially with particle number, $D4^D$ grows doubly exponentially. This deliberately large example isolates the effect of choosing a shell after the draw. It gives a sufficient count for a particular witness. The thresholds for general errors require a separate argument.

\section{Uniform control on one shell}
\begin{proof}[Proof of Theorem~\ref{one}]
Write $F(v)=\X(p(v))$. Grouping the exponentials in the proof of \eqref{cap} gives independent $G_\nu\sim\mathrm{Gamma}(d_\nu,1)$ with total $G=\sum_\nu G_\nu$. Set $Y_\nu=(G_\nu-d_\nu)^2/d_\nu$. For every fixed unit vector $v$ we have
\begin{equation}\label{stat}
 F(v)\ \ \overset{\rm law}{=}\quad \frac{D}{G^2}
 \left(\sum_\nu Y_\nu-\frac{(G-D)^2}{D}\right).
\end{equation}
This follows by expanding both sides with $p_\nu=G_\nu/G$. The different probes may be dependent.

Each $Y_\nu$ has mean one and bounded eighth moment uniformly in its rank. To see this, expand the sixteenth power of a sum of $d_\nu$ centered exponentials. Each term with a singleton index has zero expectation. At most eight distinct indices remain, with $O(d_\nu^8)$ choices and uniformly bounded contributions. Likewise the eighth moments of $\sum(Y_\nu-1)$ and $G-D$ are respectively $O(m^4)$ and $O(D^4)$. Markov's inequality puts both absolute deviations below $D^{7/8}$ outside an event of probability $O(D^{-3})$. In \eqref{stat} write $s=\sum Y_\nu/D$, $t=G/D$, $r=m/D$. For $|s-r|,|t-1|\le e\le1/2$,
\[
 \left|\frac{s-(t-1)^2}{t^2}-r\right|\le16e,
\]
by $|t^2-1|\le5e/2$ and $t^2\ge1/4$. A union bound therefore controls $F$ to $16D^{-1/8}$ simultaneously on any prescribed $O(D^2)$ probes, except with probability $O(D^{-1})$.

Take $e_i$ and $(e_i+\zeta e_j)/\sqrt2$ for $i<j$, $\zeta^4=1$. Put $a^\nu_{ij}=\langle e_i,P_\nu e_j\rangle$, $b^\nu_i=a^\nu_{ii}-q_\nu$. Expanding the square and averaging the exponentials gives
\begin{equation}\label{time}
 \av{\X(p(t))}=\sum_\nu q_\nu^{-1}
 \left[\left(\sum_i w_i b^\nu_i\right)^2+
 \sum_{i\ne j}w_iw_j|a^\nu_{ij}|^2\right]=w^\top Q w .
\end{equation}
A nonzero frequency $\lambda$ contributes at most $2/(T|\lambda|)$ in modulus to the average up to time $T$. The spectral assumption separates the off-diagonal frequencies in the absolute square. In particular,
\[
 Q_{ij}=\sum_\nu q_\nu^{-1}
 \left(b_i^\nu b_j^\nu+\mathbf 1_{\{i\ne j\}}|a^\nu_{ij}|^2\right).
\]
The indicator removes diagonal terms already included in the first square. Thus $Q_{ii}=F(e_i)$. For $i\ne j$, let $A_{ij}$ be the average of $F$ over the four phases above. The cross terms have mean zero and the four squared real parts of $\zeta a^\nu_{ij}$ have mean $|a^\nu_{ij}|^2/2$. Consequently
\[
 A_{ij}=(Q_{ii}+Q_{jj}+2Q_{ij})/4,\qquad
 |Q_{ij}-r|\le 2|A_{ij}-r|+\tfrac12|Q_{ii}-r|+\tfrac12|Q_{jj}-r|.
\]
Each deviation on the right is at most $16D^{-1/8}$ on the good event. The resulting $48D^{-1/8}$ entry bound passes to the quadratic form since the $w_iw_j$ are nonnegative and sum to one. This uniform estimate falls below one only for $D>48^8\approx2.82\times10^{13}$.

Weighted Cauchy--Schwarz bounds $R^2$ above by $\sup_\psi\av{\X(p(t))}$. For an eigenstate the probabilities are constant and taking $\eta_\nu=(p_\nu-q_\nu)/q_\nu$ gives equality for that state when $p\ne q$. For $p=q$ the error is zero. This proves the two additive estimates.

For entropy we use
\begin{equation}\label{kl}
 \tfrac14\norm{p-q}_1^2\le\KL(p\Vert q)\le\X(p).
\end{equation}
The upper estimate follows from $\log z\le z-1$. The same inequality at $\sqrt{q_\nu/p_\nu}$ gives $(\sqrt{p_\nu}-\sqrt{q_\nu})^2\le p_\nu\log(p_\nu/q_\nu)-p_\nu+q_\nu$ by continuity at zero. Apply Cauchy--Schwarz with $\sum(\sqrt{p_\nu}+\sqrt{q_\nu})^2\le4$.

If $m\ge\delta D$ along a subsequence, at least half the ranks are at most $2/\delta$. For these finitely many possible ranks, $\E|G_\nu-d_\nu|$ has a positive minimum. By independence the variance of the sum of the absolute deviations is at most $\sum d_\nu=D$. Chebyshev's inequality therefore gives $\sum|G_\nu-d_\nu|\ge c_\delta D$ with probability tending to one for some $c_\delta>0$. For a fixed eigenstate,
\[
 \norm{p-q}_1\ge\frac{\sum_\nu|G_\nu-d_\nu|-|G-D|}{G}.
\]
Since $G/D\conv1$, \eqref{kl} proves necessity. Sufficiency follows from the upper bound.
\end{proof}

\section{From sparse states to every initial state}

A direct net over all unit vectors would cost too much on the exponential scales of interest. Instead we keep only large energy coefficients, retain the diagonal contribution of all other coefficients and estimate the discarded oscillations in mean square.

\begin{proposition}[Deterministic sparse reduction]\label{sparse}
Assume the spectral condition of Section~1. Let $D=md$ with $m\ge2$ and equal cell ranks $d$. For $1\le K\le D$ and $0<\eps\le1/2$, there is a set $\mathcal V$ of unit vectors, independent of the cell decomposition, of size
\begin{equation}\label{netsize}
 \mathcal N\le\binom DK(1+2/\eps)^{2K}\le
 \left(\frac{eD}{K}\right)^K(1+2/\eps)^{2K}.
\end{equation}
Write $r_{\mathcal V},s_{\mathcal V},z_{\mathcal V}$ for the maxima on this set of $\sqrt{\X(p)}$, $\KL(p\Vert q)$ and $|Z(p)-1/2|$, respectively. The binary score is needed only for even $m$. With $\tau=\sqrt{m/(2K)}$, we have
\begin{align*}
 R &\le r_{\mathcal V}+2\sqrt m\,\eps+\sqrt{2m/K},\\
 H &\le s_{\mathcal V}+h(\eps)+h(\tau)+(\eps+\tau)\log m
   &&(K\ge2m),\\
 H/\log m &\le s_{\mathcal V}/\log m+2\log 2/\log m+\eps+\tau,\\
 B &\le z_{\mathcal V}+\eps+\sqrt{2/K} &&(m\text{ even}).
\end{align*}
The last bound applies to any single projector of rank $D/2$ in even dimension.
\end{proposition}

\begin{proof}
In each $K$-dimensional coordinate space in the energy basis, choose a maximal $\eps$-separated set on its unit sphere. The balls of radius $\eps/2$ have disjoint interiors inside the ball of radius $1+\eps/2$ in real dimension $2K$. Counting supports gives \eqref{netsize}, since $K!\ge(K/e)^K$. The union covers all unit vectors supported on at most $K$ coordinates to distance $\eps$.

For a vector and its net representative, factoring differences of squared norms and applying Cauchy--Schwarz gives $\norm{p(v)-p(v')}_1\le 2\norm{v-v'}$. Thus $\sqrt{\X}$ changes by at most $2\sqrt m\,\eps$ and the mass of any subset of cells by at most $\eps$. For Shannon entropy $\Sh(p)=-\sum_\nu p_\nu\log p_\nu$, use
\begin{equation}\label{continuity}
 |\Sh(p)-\Sh(y)|\le h(t)+t\log m,\qquad t=\tfrac12\norm{p-y}_1 .
\end{equation}
Couple identical labels on their common mass, then couple the residual distributions. Conditional on one label, the other can be specified by a mismatch indicator and, on mismatch, one of $m$ labels. The entropy chain rule gives \eqref{continuity} in both directions. Here $\KL(p\Vert q)=\log m-\Sh(p)$. As $t\le\eps\le1/2$, the entropy loss on passing off the net is at most $h(\eps)+\eps\log m$.

For an arbitrary orbit let $v_t$ retain the terms of $\psi_t$ with $w_i>1/K$, without renormalization. Define
\[
 y_\nu(t)=\norm{P_\nu v_t}^2+\sum_{w_i\le1/K}w_i a^\nu_{ii}.
\]
This is a convex mixture of sparse distributions. When $v_t\ne0$ the distribution of $v_t/\norm{v_t}$ has weight $\norm{v_t}^2$. The remaining weights belong to individual energy eigenstates. All three scores are convex, so their sparse bounds pass to $y(t)$.

Only off-diagonal pairs with a discarded index remain in $p-y$. Averaging as in \eqref{time} gives
\begin{equation}\label{small}
 \av{\norm{p-y}_2^2}
 =\sum_{\substack{i\ne j\\\min(w_i,w_j)\le1/K}}
 w_iw_j\sum_\nu|a^\nu_{ij}|^2\le 2/K .
\end{equation}
On those pairs $w_iw_j\le(w_i+w_j)/K$. The matrix with entries $\sum_\nu|a^\nu_{ij}|^2$ has unit row and column sums by $P_\nu^2=P_\nu$ and $\sum_\nu P_\nu=I$. Weighted Cauchy--Schwarz and the root mean square triangle inequality now give the bound on $R$. For $B$ apply the same calculation directly to $P_{\rm h}$. The row sums are $\norm{P_{\rm h}e_i}^2\le1$, and likewise for column sums. Thus the squared binary remainder has mean at most $2/K$ with no factor of $m$.

For $t_{\rm v}=\norm{p-y}_1/2$, Cauchy--Schwarz gives $\av{t_{\rm v}}\le\tau$. If $K\ge2m$ then $\tau\le1/2$, so concavity and monotonicity on $[0,1/2]$ give $\av{h(t_{\rm v})}\le h(\av{t_{\rm v}})\le h(\tau)$. In particular $K=m^2$ gives $\tau=1/\sqrt{2m}$. Apply \eqref{continuity} to finish the bound for $H$. For fractional entropy, use $h\le\log 2$ twice, which needs no restriction on $K$.
\end{proof}

\section{Four one-shell tail exponents}
\begin{theorem}\label{tails}
Let $m\to\infty$ and $D=md$ with equal cell ranks. Under the respective rank conditions in Theorem~\ref{many}, the four limits are
\begin{align*}
 \lim \tfrac{\sqrt m}D\log\PP(R\ge x)&=-x &&(x>0),\\
 \lim \tfrac{\log m}D\log\PP(H\ge x)&=-x &&(x>0),\\
 \lim \tfrac1D\log\PP(B\ge x)&=\tfrac12\log(1-4x^2) &&(0<x<1/2),\\
 \lim \tfrac1D\log\PP(H/\log m\ge\omega)&=\log(1-\omega) &&(0<\omega<1).
\end{align*}
The binary limit holds for any sequence of even $D\to\infty$ and a Haar projector of rank $D/2$.
\end{theorem}

We prove the first three limits here and the fractional limit in Section~7. Each upper bound uses a net with log size negligible compared with the speed. Each lower bound uses one eigenstate chosen before the measurement.

\subsection*{Reverse relative entropy}
For a prescribed unit vector put $J=\KL(q\Vert p)$. Grouping exponentials as in \eqref{stat} gives a density proportional to $\prod_\nu p_\nu^{d-1}$. Relative to uniform probability on the simplex the density on its interior is exactly $C_{m,d}\exp(-(D-m)J)$. Its maximum satisfies
\[
 1\le C_{m,d}\le eD^{m-1}.
\]
Indeed the simplex contracted about $q$ by a factor $1/D$ has relative volume $D^{-(m-1)}$. On it the density is at least $C_{m,d}(1-1/D)^{D-m}\ge C_{m,d}/e$ since $(D-1)\log(1+1/(D-1))\le1$. Hence
\begin{equation}\label{density}
 \PP\{\exists v\in\mathcal V:\ J(p(v))\ge j\}
 \le \mathcal N eD^{m-1}\exp(-(D-m)j),
\end{equation}
where $J(p)=\KL(q\Vert p)$. Net points need no mutual independence.

For $z=mp_\nu>0$ let $f(z)=z-1-\log z$ and $g(z)=z\log z-z+1$. Since $\sum_\nu mp_\nu=m$, the linear terms cancel in both sums, giving
\[
 \sum_{\nu=1}^m f(mp_\nu)=m\,J,\qquad
 \sum_{\nu=1}^m g(mp_\nu)=m\,\KL(p\Vert q).
\]
The inequality $\log\sqrt z\le\sqrt z-1$ yields $f(z)\ge(\sqrt z-1)^2$. Factoring $z-1$ gives $|z-1|\le f(z)+2\sqrt{f(z)}$. Taking Euclidean norms and using $\norm{f}_2\le\norm{f}_1$ yields the first of
\begin{equation}\label{three}
 \sqrt{\X(p)}\le\sqrt m J+2\sqrt J,\qquad
 \KL(p\Vert q)\le(4+\log m)J .
\end{equation}
For $z\le1$, $g(z)\le(z-1)^2\le4f(z)$. For $z\ge1$, use $g(z)=(\log z-1)f(z)+\log^2z$ and $\log z\le2(\sqrt z-1)$. This proves the second bound. On the boundary $J=+\infty$, making both bounds automatic. Grouping coordinates decreases either divergence by Jensen's inequality applied within each group, using $z\log z$ with reference weights $q_\nu$ for the forward direction and $-\log z$ with the same weights for $J$.

\subsection*{Normalized observables}
Write $\ell=\log m$. Assume $d/(\sqrt m\,\ell)\to\infty$. Set
\[
 u=\frac{d}{\sqrt m\log(md)},\quad
 K=\lfloor m\sqrt u\rfloor,\quad \eps=m^{-1}.
\]
Indeed $u\to\infty$. Writing $d=\sqrt m\,\ell\,a$ with $a\to\infty$, we have $1/u=(3\ell/2+\log\ell+\log a)/(a\ell)\to0$. Thus $K/m\to\infty$ and $K/D\to0$. Proposition~\ref{sparse} gives vanishing errors. Since $D/K\le d$ eventually, \eqref{netsize} gives
\[
 \frac{\log\mathcal N+1+(m-1)\log D}{d\sqrt m}
 =O(u^{-1/2}+u^{-1})=o(1).
\]
Fix $0<b<x$. If every probe has $J<b/\sqrt m$, then $R\le b+2\sqrt b\,m^{-1/4}+o(1)<x$ eventually. Since $(D-m)/D\to1$, \eqref{density} gives the upper rate $-b$ at speed $D/\sqrt m$. Let $b\uparrow x$.

\subsection*{Absolute entropy deficit}
Assume $d/(\ell^3\log\ell)\to\infty$ and choose
\[
 u=\frac{d}{\ell^3\log(ed)},\quad
 K=\lfloor m\ell^2\sqrt u\rfloor,\quad \eps=\ell^{-2}.
\]
Writing $d=\ell^3(\log\ell)a$ gives $1/u=(1+3\log\ell+\log\log\ell+\log a)/(a\log\ell)\to0$. Now $K/D\le\sqrt{\ell/(d\log(ed))}\to0$ and $\tau\ell=O(u^{-1/4})$. The entropy errors in Proposition~\ref{sparse} vanish. Since $\log(1+2\ell^2)=O(\log(ed))$ and $D/K\le d$ eventually,
\[
 \frac{\log\mathcal N+1+(m-1)\log D}{md/\ell}
 =O\!\left(u^{-1/2}+\frac{\ell^2+\ell\log d}{d}\right)=o(1).
\]
If all probes have $J<b/\ell$ for $0<b<x$, then $H\le b+4b/\ell+o(1)$. Use \eqref{density} at speed $D/\ell$ and let $b\uparrow x$.

For the two lower bounds take $b>x$. The event $X\ge b/\sqrt m$ in \eqref{cap} gives $R\ge b-1/\sqrt m$ by the normalized first-cell projector. Similarly $X\ge b/\ell$ gives $H\ge b-h(b/\ell)$ by \eqref{binary}, since $z\log m-h(z)$ increases for $z\ge1/m$. The two logarithmic rates follow from $s\log(1-b/s)\to-b$ as $s\to\infty$, followed by $b\downarrow x$.

\subsection*{A fixed binary observable}
For a fixed unit vector, $Z$ has the $\mathrm{Beta}(D/2,D/2)$ law. Its density is proportional to $[z(1-z)]^{D/2-1}$. The reciprocal normalizing integral is
\[
 (D-1)\binom{D-2}{D/2-1}\le D\,4^{D/2-1}.
\]
Integrating on the two tails, whose combined length is at most one, gives
\[
 \PP\{|Z-1/2|\ge b\}\le D(1-4b^2)^{D/2-1},\qquad 0<b<1/2 .
\]
For large $D$ take $K=\lfloor\log D\rfloor$, $\eps=1/\log D$. Then $\log\mathcal N=O((\log D)^2)=o(D)$ and the binary approximation error vanishes. For $0<b<x$, $B\ge x$ forces some probe to deviate by at least $b$ eventually. Union over probes and let $b\uparrow x$.

Conversely take $x<y<1/2$. For one eigenstate, integrate the numerator over $[1/2+x,1/2+y]$ and bound the denominator by $4^{1-D/2}$. This yields
\[
 \PP(B\ge x)\ge \PP\{Z(e_1)\ge1/2+x\}
 \ge (y-x)(1-4y^2)^{D/2-1},
\]
where $Z(e_1)$ abbreviates $Z(p(e_1))$. Taking logarithms, dividing by $D$ and letting $D\to\infty$ followed by $y\downarrow x$ proves the binary limit.

\section{A fractional entropy loss and an exponent for coherence}
The fourth growth law requires deviations of order $\log m$. For a single Haar vector we can allow any common cell rank, even one.

\begin{theorem}[Fractional entropy loss]\label{fraction}
Let $D=md$ with arbitrary positive integer $d=d(m)$ and $m\to\infty$. For a Haar unit vector in $\C^D$, $m$ fixed mutually orthogonal cells of equal rank $d$, and $0<\omega<1$,
\begin{equation}\label{wake}
 \lim_{m\to\infty}\frac1D\log
 \PP\{\KL(p\Vert q)\ge\omega\log m\}=\log(1-\omega).
\end{equation}
When $d=1$, the Shannon entropy of the squared coordinates is the relative entropy of coherence $C_r$. Thus the exponent of $\PP(1-C_r/\log D\ge\omega)$ is $-\log(1-\omega)$, attaining the bound of Wakakuwa \cite[Theorem~12 and end of \S VII]{waka}.
\end{theorem}

\begin{proof}
For a lower bound on the probability take $X\ge\omega+\log 2/\log m$ in \eqref{cap} and use \eqref{binary}. This is the large-coordinate mechanism in \cite{waka}.

For the converse set $A=(\log m)^2$ and let $S=\{\nu:mp_\nu>A\}$, $s=p(S)$. For sufficiently large $m$,
\[
 |S|\le m/A,\qquad \KL(p\Vert q)\le s\log m+\log A.
\]
Indeed each term outside $S$ is at most $p_\nu\log A$. Thus $s\ge b=\omega-\log A/\log m$. There are at most $(m+1)m^{m/A}$ eligible sets, with log count $o(D)$.

Fix a nonempty eligible set of relative size $r=|S|/m\le1/A<b$. Its mass has the law $U/(U+V)$ for independent unit-rate gammas of shapes $Dr,D(1-r)$. Apply Markov's inequality to $\exp(t[(1-b)U-bV])$ with $t=(b-r)/(b(1-b))$. The factors $1-t(1-b)=r/b$ and $1+tb=(1-r)/(1-b)$ are positive. Since a unit exponential has moment generating function $(1-t)^{-1}$ for $t<1$,
\[
 \PP\{p(S)\ge b\}
 \le \exp\!\left[-D\left(r\log\frac rb+(1-r)\log\frac{1-r}{1-b}\right)\right].
\]
The expression in parentheses tends uniformly to $-\log(1-\omega)$ by continuity at $(0,\omega)$. The union bound completes the proof.
\end{proof}

\subsection*{A second upper bound for pure-state coherence}
When $d=1$ one can avoid exponential moments altogether. Keep $A,b,S$ as above and set $k=\lfloor m/A\rfloor$. Round $p_i$ down to a multiple of $1/m$ on $S$ and put zero elsewhere, obtaining $v$. Then $p\ge v$ coordinatewise and $\sum v_i\ge b-k/m$. Each such $v$ can be encoded in $k$ slots, each containing an index and a numerator from $0$ to $m$, padding unused slots by zeros. Hence there are at most $[m(m+1)]^k$ possibilities. For a fixed $v$, translation and scaling of the uniform simplex give
\[
 \PP(p\ge v)=(1-\textstyle\sum_i v_i)^{m-1}.
\]
The log count is $o(m)$ and $b-k/m\to\omega$, giving the same exponent. This argument also shows why one cannot simply assume that a single large component causes every large deficit. Many moderately large components are allowed, but their possible discretized profiles cost only $e^{o(m)}$ in the union bound.

The estimates can converge slowly. At $m=10^6$, the subtraction $\log A/\log m=2\log\log m/\log m$ in the mass threshold is still about $0.38$.

\subsection*{From a Haar vector to all orbits}
\begin{proof}[Proof of the fourth limit in Theorem~\ref{tails}]
The lower bound follows by using one energy eigenstate in Theorem~\ref{fraction}. For the upper bound, the third inequality of Proposition~\ref{sparse} would require $K/m\to\infty$ to make $\tau$ vanish. Since $K\le md$, this would force $d\to\infty$. Approximating the mass of small sets of cells instead allows $K=\lfloor m/\log m\rfloor<m$ and covers every $d\ge1$.

Put $\ell=\log m$, $A=\ell^2$, $k=\lfloor m/A\rfloor$ and
\[
 W_k(p)=\max_{|S|\le k}\sum_{\nu\in S}p_\nu .
\]
The set $S$ of heavy cells satisfies $|S|\le\lfloor m/A\rfloor=k$ since each has mass greater than $A/m$. Thus the preceding proof gives $\KL(p\Vert q)\le W_k(p)\log m+\log A$. The function $W_k$ is convex and changes by at most total variation. For the mixture $y$ constructed in Proposition~\ref{sparse}, Cauchy--Schwarz on the maximizing set gives
\[
 W_k(p(t))\le W_k(y(t))+\sqrt{k}\,\norm{p(t)-y(t)}_2 .
\]
By convexity, $W_k(y(t))$ is at most the largest value on the net plus $\eps$. Cauchy--Schwarz in time and \eqref{small} give
\[
 \av{\norm{p(t)-y(t)}_2}\le
 \sqrt{\av{\norm{p(t)-y(t)}_2^2}}\le\sqrt{2/K}.
\]
Averaging and taking the supremum over initial states now yields
\[
 \frac H{\log m}\le\max_{v\in\mathcal V} W_k(p(v))
 +\eps+\sqrt{2k/K}+\frac{\log A}{\log m}.
\]
Choose $K=\lfloor m/\ell\rfloor$ and $\eps=1/\ell$ for large $m$. The additive errors tend to zero. By \eqref{netsize},
\[
 \frac{\log\mathcal N}{D}
 =O\left(\frac{\log(ed)+\log\ell}{d\ell}\right)=o(1)
\]
uniformly for $d\ge1$. For fixed $0<b<\omega$, the event $H/\log m\ge\omega$ therefore requires a probe with $W_k\ge b$ for large $m$. The gamma bound in the proof of Theorem~\ref{fraction}, now with this fixed $b$, bounds the probability for any prescribed probe and eligible nonempty set by $\exp\{D(\log(1-b)+o(1))\}$ uniformly in the set. Both the probe count and the set count have logarithm $o(D)$. Take their union and let $b\uparrow\omega$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{many}]

For each statistic let $p$ be its one-shell probability of reaching level $x$. In the row order of Theorem~\ref{many}, the speeds $v$ and rates $I_0(x)$ are
\[
 \left(\frac{D}{\sqrt{m}},\,\frac{D}{\log m},\,D,\,D\right)
 \quad\text{and}\quad
 \left(x,\,x,\,-\tfrac12\log(1-4x^2),\,-\log(1-x)\right).
\]
Theorem~\ref{tails} gives $\log p/v\to-I_0(x)$, with each rate strictly increasing on the interior of its range. If $\log L/v\to c<I_0(x)$ then $Lp\to0$ bounds the probability of any exceedance. If $c>I_0(x)$, independence bounds the probability of no exceedance by $e^{-Lp}\to0$. Thresholds on either side of $I_0^{-1}(c)$ prove the claim, with nonnegativity giving the lower bound at $c=0$.
\end{proof}

\subsection*{How large a cell mass can a frozen state sustain?}
Let $C_*$ be the largest single-cell mass of any energy eigenstate over the $L$ independent shells. For every common rank $d=d(m)\ge1$, if $m\to\infty$ and $\log L/D\to c\in[0,\infty)$, we have the following convergence in probability
\[
 C_*\xrightarrow{\ \mathbb{P}\ } 1-e^{-c}.
\]
Indeed \eqref{binary} applied to the maximizing cell gives $C_*\le (H_*+\log 2)/\log m$, so Theorem~\ref{many} supplies the upper bound. Conversely, for $0<x<1-e^{-c}$ use one preassigned coordinate of one preassigned eigenvector per shell. By \eqref{cap},
\[
 \PP(C_*<x)\le\exp\{-L(1-x)^{D-1}\}\longrightarrow0.
\]
Nonnegativity suffices for $c=0$. In particular, the probability of reaching three quarters tends to zero for $c<\log 4$ and to one for $c>\log 4$. At $c=\log 4$ the limiting mass alone does not decide whether the threshold is reached. The factor $D$ in Theorem~\ref{counter} gives an explicit success bound there.

\begin{shellcor}[Unequal shells]\label{unequal}
Consider shells indexed by $a\ge2$, each satisfying the spectral assumption, with even $m_a$, ranks $m_a^2$ and $D_a=m_a^3$. Assume Haar marginals and allow arbitrary dependence across shells. If $D_a^{5/6}/\log a\to\infty$, then almost surely
\[
 \lim_{n\to\infty}\sup_{a\ge n}\max\{R_a,H_a,B_a\}=0 .
\]
Thus for any fixed tolerance the probability of simultaneous success in every shell from $n$ onward tends to one. Any eventual lower bound $D_a\ge a^\delta$ with $\delta>0$ suffices.
\end{shellcor}
\begin{proof}
The summability argument follows the pattern of Maples \cite[Theorem~1.2]{maples} for random spectral bases. Here the new input is the rate in Theorem~\ref{tails}. Fix $0<x<1/2$. The slowest of the first three speeds in Theorem~\ref{tails} is eventually $D_a/\sqrt{m_a}=D_a^{5/6}$. For some $c_x>0$ and all large $a$, the probability of any error reaching $x$ in shell $a$ is at most $3\exp(-c_xD_a^{5/6})\le3a^{-2}$. The union bound over $a\ge n$ gives the probability claim. Apply the first Borel--Cantelli lemma at countably many tolerances decreasing to zero.
\end{proof}

More generally, let $m_a$ be even with $m_a\to\infty$ and take equal ranks $d_a$ in shell $a$, so $D_a=m_a d_a$. The same conclusion holds if
\[
 \frac{d_a}{\sqrt{m_a}\log m_a}\longrightarrow\infty,\qquad
 \frac{D_a}{\sqrt{m_a}\log a}\longrightarrow\infty.
\]
The first condition gives all three rates in Theorem~\ref{tails}. The second makes the bound $3\exp(-c_x D_a/\sqrt{m_a})$ summable.

\section{Consequences and relation to earlier work}
Theorems~\ref{one}--\ref{many} separate the accuracy of a prediction within one energy shell from the number of shells over which it must hold. For instance, when $m$ is even and $d/(\sqrt m\log m)\to\infty$, all three errors $R_*,H_*,B_*$ vanish in probability if $\log L=o(D/\sqrt m)$. At $\log L\sim cD/\sqrt m$ for $c>0$, the worst normalized observable error tends to $c$ while the entropy deficit and the binary error still vanish. Thus even the point at which simultaneous typicality fails depends on what is measured.

The construction concerns the scope of a probability guarantee. It gives no evidence that a particular physical system realizes this many independently rotated shells. The fixed-shell result remains available for an energy window specified in advance, and the summability condition in Section~2 gives a sufficient guarantee for a prescribed family. Corollary~\ref{unequal} makes this explicit for shells of growing dimension.

\subsection*{Earlier work}
Goldstein and coauthors \cite[Appendix B]{comment} explicitly distinguish their choice of one shell from von Neumann's wider notation. Their discussion of the order of state and decomposition quantifiers and the theorems in \cite{normal,lopes} concern a prescribed space. Strong normality in \cite{normal} includes cellwise relative control, which \eqref{metrics} does not require. Asadi, Bakhshinezhad and Rezakhani \cite{asadi} address resonances and degeneracy. Teufel, Tumulka and Vogel \cite{ttv} study random Hamiltonians and typical initial states. Our Hamiltonian is fixed and the state may be chosen after seeing the decomposition.

Independent random bases in a direct sum occur in Zelditch \cite{zelditch}. Maples \cite{maples} studies equidistribution of random basis vectors in spectral blocks. Here we seek rates for time-averaged errors uniformly over superpositions. Nagasawa and coauthors \cite[Theorem~2 in the preprint]{naga} bound the probability of a large observational entropy deficit under Haar evolution for an arbitrary fixed input. Singh, Zhang and Pati \cite{singh} study typical coherence. Wakakuwa \cite{waka} obtains reverse relative entropy rates at fixed subsystem dimension and asks separately for the exact coherence exponent. Theorem~\ref{fraction} uses a growing number of cells and the small set carrying a large fraction of the mass. 

Reimann \cite[Eqs.~(5) and (10)]{reim} controls both the temporal variance of a fixed observable about its time mean and the deviation of that mean from equilibrium, uniformly over initial states. Together these already give an exponential bound in $D$ for a fixed binary projector. Indeed, a mean square of at least $x^2$ requires either variance at least $x^2/2$ or absolute bias at least $x/\sqrt2$. A union bound thus suffices when $\log L=o(D)$, even without independence. Theorem~\ref{tails} identifies the exact binary rate and the rates for the supremum over normalized observables and for both entropy scales. Proposition~\ref{sparse} explains how these rates survive optimization over evolving states.

\subsection*{Formal and computational checks}
The source archive at \href{https://doi.org/10.5281/zenodo.25796407}{doi:10.5281/zenodo.25796407}, also embedded in this PDF, contains the manuscript, Lean 4.28.0 sources with Mathlib v4.28.0, an axiom audit and independent numerical checks. For Theorem~\ref{one}, the formal results include the gamma normalization identity, constant Fourier coefficient, four-phase reduction and entropy bounds. For Theorem~\ref{counter} they include the finite independent-cut count and entropy witness. For Theorems~\ref{many}--\ref{fraction} they include a sparse tail inequality, divergence estimates, rate transfers under hypotheses, heavy-set inequalities and the gamma tilt calculation. The page~53 example and inequalities are also formalized. The recorded audit lists 55 named results using only standard Lean axioms.

Theorems~\ref{one}--\ref{fraction}, Proposition~\ref{sparse}, the frozen-state limit and Corollary~\ref{unequal} have paper proofs. None is formalized end to end. In particular the continuous-time averages, distribution laws, moment bounds, coverings and probabilistic arguments for the expanded rank ranges remain outside Lean. The README gives the exact scope of the modules. Numerical tests are independent of the proofs.

\bigskip\noindent\begin{minipage}{\linewidth}{\footnotesize\textbf{Use of AI tools.} This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work and drafting text. The author directed the research, provided oversight of the work, made the decisions on its scope and presentation, reviewed the content and takes full responsibility for it.\par}\end{minipage}
\end{document}